\documentclass[11pt]{article}
\usepackage[a4paper,margin=29mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,tikz}
\usepackage[hidelinks,pdfencoding=auto]{hyperref}
\usepackage{bookmark}
\hypersetup{pdfsubject={Measurable lattice tilings under rotations},pdfkeywords={Steinhaus problem, lattice tilings, circular averages, quadratic forms},pdfauthor={Obinna Okechukwu},pdftitle={Measurable Steinhaus sets do not exist in the plane}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}

\newcommand{\ind}{\mathbf 1}
\newcommand{\dd}{\,d}
\newcommand{\eps}{\varepsilon}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\cL}{\mathcal L}
\newcommand{\pair}[2]{\langle #1,#2\rangle}
\newcommand{\hi}{\mathrm{Id}}
\title{Measurable Steinhaus sets do not exist in the plane}
\author{Obinna Okechukwu}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Steinhaus (1957) asked whether a set in the plane can meet every isometric copy of the square lattice in exactly one point. Jackson and Mauldin constructed such a set using the axiom of choice, leaving the measurable case open. We prove that for every positive integer $k$ and every nonempty open arc $I$, no Lebesgue measurable set meets $x+R_\theta\mathbb Z^2$ in exactly $k$ points for almost every angle $\theta$ in $I$ and almost every translation $x$, where $R_\theta$ denotes rotation through $\theta$. This answers the measurable planar Steinhaus problem. We extend the result to every plane lattice whose squared lengths become integers after dilation. In fact, for a set of finite positive area, even the count averaged against a smooth probability density on the angles must vary with $x$. When $x$ lies in the set, the lattice point at $x$ already contributes one. We show that compensating for this contribution forces the area outside large disks to decay so rapidly that the set is invariant under translation up to null sets. The results are formalized in Lean.
\end{abstract}



\section{Introduction}

A half-open unit square meets every translate of $\Z^2$ in one point. Can a single set do this for every rotation of $\Z^2$? Steinhaus asked the question in 1957 \cite[p.~947]{KP}. Sierpi\'nski recorded it the following year \cite[p.~193]{Sierpinski}. Jackson and Mauldin \cite[Theorem~1.1]{JM} gave an affirmative answer using choice. They also showed that no such set has the Baire property \cite[Theorem~1.2]{Survey}. The distinction between exact and almost everywhere counts matters here. Replacing a Lebesgue measurable set by a Borel representative preserves the count for almost every translation at each fixed angle, but may destroy the exact property.

For two prescribed rotations, Grepstad and Kolountzakis \cite[Theorem~1]{GK} constructed a bounded measurable common fundamental domain. For all rotations of the square lattice, Croft \cite{Croft} and Beck \cite{Beck} ruled out bounded measurable sets by geometric and Fourier arguments, respectively \cite[\S0.3]{Estimate}. Kolountzakis \cite[Theorem~1]{Strip} extended the Fourier argument to sets whose area outside a strip $|x\cdot u|\le R$, for one fixed unit vector $u$, is at most $\exp(-KR^2\sqrt{\log R})$ for all large $R$ and sufficiently large $K$. He then proved that a measurable Steinhaus set $E$ must have
$\int_E |x|^\alpha\dd x=\infty$ for every $\alpha>10/3$, even for almost every translation at each angle in a dense set \cite[\S\S0.3--0.4]{Estimate}.

Kolountzakis and Wolff \cite[Theorem~2]{KW} related this moment condition to the circle problem. An error $O(R^\beta)$ from $\pi R^2$ in the count of integer points in a disk of radius $R$ about zero, with $\beta<1$, forces divergence for $\alpha>\beta/(1-\beta)$. In particular they obtained this for $\alpha>46/27$. Their observation after Theorem~3 includes any fixed positive integer count for almost every motion. We prove nonexistence from finite area alone, even for a short interval of rotations and an arbitrary fixed positive count.

Write $R_\theta$ for counterclockwise rotation through $\theta$. For a full-rank plane lattice $\Gamma$ and a measurable set $E$, let
\[
 C_E(x,\theta)=\sum_{v\in\Gamma}\ind_E(x-R_\theta v).
\]
This counts the points of $E$ in $x+R_\theta\Gamma$. We use a Borel representative of $E$ since changing $E$ on a null set changes the count only on a null set of translations for each angle. We call $\Gamma$ \emph{arithmetic} if after a common dilation all its squared lengths are integers. By polarization this is equivalent to its Gram matrix being proportional to a rational matrix. The square and triangular lattices are examples.

\begin{theorem}\label{thm:arc}
Let $\Gamma$ be arithmetic, $k$ a positive integer and $I$ a nonempty open arc. There is no Lebesgue measurable $E\subset\R^2$ for which $C_E(x,\theta)=k$ for almost every $\theta\in I$ and almost every $x\in\R^2$.
\end{theorem}

All numbered results in this paper have been verified in Lean 4 without additional axioms. The formalization is publicly available in \cite{LeanFormalization}.

The arithmetic hypothesis places the planar result alongside a higher-dimensional theorem. Kolountzakis and Wolff \cite[Theorem~1]{KW} excluded measurable Steinhaus sets for $\Z^d$ when $d\ge3$. Mauldin and Yingst \cite[Theorem~1]{MY} extended the quadratic-form argument of Kolountzakis and Papadimitrakis \cite[Theorems~1--2]{KP} to a criterion for general lattices. It suffices to find a lattice whose lengths all occur in the dual lattice and whose covolume divided by the dual covolume is not an integer. Chan and Mauldin \cite[Theorem~1.3]{CM} verified the obstruction in dimensions at least three for every lattice that becomes integral under dilation. This is the same arithmetic condition by polarization. For the square lattice, however, every lattice with those lengths has integer covolume \cite[Theorem~3]{KP}. In the plane we use the multiplicities of the lengths.

We obtain the obstruction from a single angular average. The probability density in this average may be concentrated on an arbitrarily short arc.

\begin{theorem}\label{thm:mean}
Suppose $\Gamma$ is arithmetic and $0<|E|<\infty$. For any smooth nonnegative $2\pi$-periodic function $w$ of mean one,
\[
 x\longmapsto\int_0^{2\pi} C_E(x,\theta)\,w(\theta)\,\frac{d\theta}{2\pi}
\]
is not constant almost everywhere.
\end{theorem}

Indeed, write $V$ for the area of a fundamental cell of $\Gamma$. Integration over one cell of $R_\theta\Gamma$ at any good angle in Theorem~\ref{thm:arc} gives $|E|=kV$ by Tonelli's theorem. For a smooth probability density $w$ supported in $I$, Fubini's theorem makes the angular mean equal to $k$ almost everywhere, contrary to Theorem~\ref{thm:mean}.

\subsection{The deficit}

The origin contributes a full unit to $C_E(x,\theta)$ whenever $x\in E$. We separate it by writing
\begin{equation}\label{eq:mu}
 \mu=\int_0^{2\pi}\sum_{v\in\Gamma\setminus\{0\}}\delta_{R_\theta v}
       w(\theta)\,\frac{d\theta}{2\pi},\qquad G_Y=\mu*\ind_Y .
\end{equation}
Opposite vectors make $\mu$ even for every $w$. For $f=\ind_E$ the full mean is $g=f+G_E$. If it were constant, its value would be $|E|/V$. Indeed any translate of a disk of radius $R$ contains $\pi R^2/V+O_\Gamma(1+R)$ points of a rotated lattice, by comparison with its cells. Integrating this count against $f$ and $w$ and dividing by $\pi R^2$ gives $|E|/V$ in the limit. Consequently, on $E$ itself the other lattice points would supply only $|E|/V-1$.

For a function $u$ let $\Delta_hu(x)=u(x+h)-u(x)$. The following result turns any fixed deficit into a lower bound for oscillation.

\begin{theorem}\label{thm:def}
Let $\Gamma,w,\mu$ be as in Theorem~\ref{thm:mean} and \eqref{eq:mu}.
Suppose $f$ vanishes off a measurable $E$ of finite positive area and
$0<d_*\le f\le C$ on $E$. Put
\[
 G=\mu*f,\qquad g=f+G,\qquad b=V^{-1}\int_{\R^2} f .
\]
If $G$ is essentially bounded and for some $\lambda>0$
\begin{equation}\label{eq:def}
 G(y)\le b-\lambda\qquad\text{for almost every }y\in E,
\end{equation}
then on some bounded disk $B$,
\[
 \limsup_{h\to0}|h|^{-1}\int_B|\Delta_h g|^2>0 .
\]
\end{theorem}

A constant mean has zero translation differences and for an indicator satisfies \eqref{eq:def} with $\lambda=1$. This proves Theorem~\ref{thm:mean} from Theorem~\ref{thm:def}. In Section~\ref{sec:tail} the lower bound $d_*$ controls $G_E$
by $G/d_*$ and turns a change in membership of $E$ into a jump of
at least $d_*$. General integrable functions can have constant
means. For instance, the squared modulus of the inverse Fourier transform of a smooth bump supported close enough to zero has constant periodization for every rotation. Its Fourier transform misses the nonzero dual lattice points at all angles.

\subsection{From oscillation to tail decay}

In the argument of Kolountzakis and Wolff \cite[Corollary~2.2 and Lemma~3.3]{KW}, averaging a lattice tiling over directions gives an identity involving circles. Regularity of the resulting circle sum is incompatible with a jump in the value of an indicator. The difficulty in the plane is the contribution of distant circles. On a bounded disk the circles of radii comparable to $R$ smooth by half a derivative at a cost about $R$ in norm. Direct summation over dyadic shells thus calls for more than two powers of decay of $|E\setminus B(0,R)|$. Finite area supplies no rate.

We use \eqref{eq:def} to derive the missing decay. Consider a bounded part of $f$ carrying nearly all its integral. From a distant point $y\in E$, its average over lattice circles falls below $b$ by at least $\lambda$. Moving the center a little and averaging over those displacements brings the average close to $b$. Suppose that these points $y$ occupy a region of area $m$. Their combined discrepancy is at least a constant times $m$. After smoothing, the combined circle sum has local $L^2$ norm at most a constant times $m^{2/3}$ up to a power error in the radius. Cauchy--Schwarz then forces a change of order at least $m^{1/3}$ in the bounded part of $f$ between two scales of smoothing. If $g$ has little oscillation, the remaining terms in $g$ must compensate. Only a band of intermediate radii can do so, and if its area in $E$ is $M$, its contribution is at most a constant times $\sqrt M$. Thus $m\lesssim M^{3/2}$ up to a power error.

For this first improvement we need the inequality on $N\le |y|\le N^{1.0001}$ with no logarithmic factor. When two centers are close, the two squared radii can be forced to differ by a single integer. For opposite centers it is their sum that varies little. In either case a prime dividing that integer divides both squared radii or neither, so we must estimate their representation numbers together. Section~\ref{sec:sumshort} shows how a single such sum can also concentrate the nearly tangent intersections. Even summing a uniform bound on separate dyadic pieces could lose too much. The next improvement uses a stronger exponent on a single dyadic annulus, where powers of $\log N$ can by then be absorbed. Section~\ref{sec:local} develops the local estimates and selects circles retaining nearly the entire mean. Section~\ref{sec:energy} proves the two second moment estimates. Section~\ref{sec:tail} uses them to prove Theorem~\ref{thm:def}. Section~\ref{sec:ext} treats more general point sets by extracting an arithmetic sublattice of frequencies.

\section{Circular averages on a fixed disk}\label{sec:local}

A common dilation of space and lattice preserves the hypotheses and the vanishing or nonvanishing of the limsup in Theorem~\ref{thm:def}, by change of variables. We choose the scale so that squared lengths in lattice coordinates are given by
\[
 Q(u,v)=A_0u^2+B_0uv+C_0v^2,\quad
 D=4A_0C_0-B_0^2>0,
\]
with relatively prime integral coefficients. Let $r_Q(n)$ count the representations of $n$ by $Q$. Write $\sigma_t$ for uniform probability measure on the circle of radius $t$. On the circle of radius $\sqrt n$ the angular density of $\mu$ relative to $\sigma_{\sqrt n}$ is
\[
 A_n(\alpha)=\sum_{\substack{v\in\Gamma\\ |v|^2=n}}w(\alpha-\arg v).
\]
Each fixed derivative is $O_w(r_Q(n))$. Throughout, constants may depend on the lattice, the density, the fixed observation disk and fixed exponents. We write $\cL_R=1+\log R$ for $R\ge1$. Let $P_T$ denote convolution with $T^2\psi(T\cdot)$ for a fixed smooth radial probability density $\psi$ supported on the unit disk and positive in its interior. We use the Fourier phase $e^{-2\pi i x\cdot\xi}$.

\subsection{Half a derivative}

At the origin in frequency, the transform of a sum of $O(R^2)$ probability measures can be as large as $R^2$. We need a norm bound of order $R$ before taking differences. Localizing one side of the convolution to a fixed disk permits us to average the multiplier on unit squares, which recovers this factor of $R$.

\begin{lemma}\label{lem:half}
Let $\nu$ be a sum over distinct integers $n$ of circles $\sigma_{\sqrt n}$ with $cR\le\sqrt n\le CR$, $R\ge1$, weighted by angular densities of $C^3$ norm at most $W$. For $T\ge2$ and $u$ supported on a fixed disk,
\begin{equation}\label{eq:half}
 \|\nu*(\hi-P_T)u\|_2\lesssim WR T^{-1/2}\|u\|_2 .
\end{equation}
The same bound holds for arbitrary $L^2$ input when the output norm is taken on a fixed disk. One may replace $\hi-P_T$ by $\Delta_h$ for $|h|=1/T$, or omit it and the factor $T^{-1/2}$.
\end{lemma}

\begin{proof}
For a unit vector $\omega$, write $e_\alpha=(\cos\alpha,\sin\alpha)$. If $\|A\|_{C^3}\le W$, then for $z\ge1$,
\begin{equation}\label{eq:circle}
 \int e^{-iz\omega\cdot e_\alpha} A(\alpha)\frac{d\alpha}{2\pi}
 =z^{-1/2}\big(c_+(\omega)e^{iz}+c_-(\omega)e^{-iz}\big)
   +O(Wz^{-3/2}),
\end{equation}
with $|c_\pm|\lesssim W$. To see this, change variables to $\omega\cdot e_\alpha$ and combine the two branches. Near either endpoint, in the inward coordinate $v$, subtract the leading term $c v^{-1/2}e^{-v}$ on the positive half-line after localizing the original density. The sum of the two angular amplitudes is even in the relative angle. Taylor's formula and $v=1-\cos\alpha$ in relative coordinates give bounds $O(Wv^{1/2-j})$ for the remainder and its first two derivatives, $0\le j\le2$. Integration up to $1/z$ costs $O(Wz^{-3/2})$ in absolute value. Two integrations by parts give the same bound on the rest. The subtracted terms have transforms proportional to $(1\pm iz)^{-1/2}$ by the Gaussian integral, giving \eqref{eq:circle}. Two integrations by parts cover the smooth interior.

On a unit square $S$ with center $\xi_S$ put $L=1+|\xi_S|$. We claim
\begin{equation}\label{eq:square}
 \int_S|\widehat\nu|^2\lesssim W^2R^2/L .
\end{equation}
For $L\ge4$, use polar coordinates $t\omega$ on the square. The angular interval has length $O(1/L)$ and the radial interval has bounded length. In the leading terms of \eqref{eq:circle} the area factor $t$ cancels the square of $t^{-1/2}$. At fixed angle we are left with frequencies $\pm\sqrt n$ and coefficients $O(W/\sqrt R)$. We majorize the radial interval by a translate of a fixed smooth bump. Each pair of frequencies $\rho,\rho'$ contributes a factor $O((1+|\rho-\rho'|)^{-2})$ apart from its coefficients. Each row sum is $O(R)$ since a unit interval contains $O(R)$ such radii. There are $O(R^2)$ rows. The total error in the expansion is $O(WR^{1/2}t^{-3/2})$ before squaring. These estimates give \eqref{eq:square}. For bounded $L$, use the same majorant above $c'/R$ with $c'$ sufficiently large. Integrating the squared error against $t\dd t$ costs $O(W^2R^2)$. Below $c'/R$ use the pointwise bound $O(WR^2)$.

For input supported in the disk, take a smooth compact cutoff $\chi=1$ there. From $\widehat u=\widehat\chi*\widehat u$ and Cauchy--Schwarz,
\[
 \sum_S\sup_S|\widehat u|^2\lesssim\|u\|_2^2
\]
over the unit grid, since translates of $(1+|\xi|)^{-4}$ have bounded sum. Both difference multipliers are $O(\min(1,L/T))$ on $S$. Multiplying \eqref{eq:square} by the squared multiplier bound and summing with these suprema proves \eqref{eq:half} by Plancherel. Duality with the reflected conjugate kernel gives the local output assertion.
\end{proof}

A fixed smooth compactly supported factor $\varphi$ can be placed inside the difference on the output. Commuting it past the difference costs at most $O(T^{-1})$ times the undifferenced norm on a slightly larger disk, by the mean value theorem.

\subsection{Sampling at two resolutions}

Write $k_y$ for the translate of $\mu$ by $y$ and $R=|y|$. Restricting the vectors in \eqref{eq:mu} to a residue class $a$ of lattice coordinates modulo $d$ gives $k_{y,a,d}$.

\begin{lemma}\label{lem:disk}
For $F$ smooth and supported in a fixed disk and an integer $1\le d\le R/2$,
\begin{equation}\label{eq:disk}
 \left|\int F\dd k_{y,a,d}-\frac1{d^2V}\int F\right|
 \lesssim R^{-1/3}\|F\|_{C^1}.
\end{equation}
\end{lemma}
\begin{proof}
We give the angular variant of the classical disk smoothing argument \cite[proof of Lemma~6.2]{Guo}. For a translate of $\Gamma$ in the disk of radius $t\ge1$ about zero, the sum of $b(\arg v)$ over its nonzero points is
\[
 \frac{\pi t^2}V\int b(\alpha)\frac{d\alpha}{2\pi}+O_b(t^{2/3})
\]
uniformly in translations and rotations of a fixed smooth weight $b$.

For $b=1$ sandwich the disk between the smoothings by $P_{1/e}$ of the disks of radii $t\pm e$, where $e=t^{-1/3}$. The zero Fourier coefficient of each periodization differs from $\pi t^2/V$ by $O(te)$. For $\ell\in\Gamma^*\setminus\{0\}$, where $\Gamma^*$ denotes the dual lattice, the divergence theorem and \eqref{eq:circle} bound the disk transform by $O(t^{1/2}|\ell|^{-3/2})$. The remaining coefficients cost in total
\[
 \lesssim t^{1/2}\sum_{\ell\ne0}|\ell|^{-3/2}(1+e|\ell|)^{-4}
 \lesssim t^{1/2}e^{-1/2},
\]
since disjoint small disks give $O(1+j)$ points in a unit annulus at distance $j$. The Fourier coefficients here follow by integrating over one cell, and absolute convergence justifies evaluation at any translate.

For general $b$ cut out a fixed neighborhood of the origin smoothly, at bounded cost. Integrating in the direction $\ell/|\ell|$ gives the same boundary estimate. The derivative of $b$ introduces a smooth angular factor divided by the radius $r$. Thus the interior costs
$O_b(|\ell|^{-1}\int_1^t(r|\ell|)^{-1/2}\dd r)$ by \eqref{eq:circle}, plus $O_b(|\ell|^{-2})$ by one further integration by parts on the cutoff term. The unweighted estimate bounds the cost of smoothing at the boundary by $O_b(te+t^{2/3})$. Elsewhere sum $O_b(e/r)$ over unit annuli outside the fixed neighborhood.

For a fixed direction $\alpha$ the function $F(y+t e_\alpha)$ weights the contribution at distance $t$ from $y$. The estimate at radius $t/d$ with $b(\arg v)=w(\alpha-\arg v)$ controls the cumulative count along this ray. Integration by parts costs $O((R/d)^{2/3}\|F\|_{C^1})$ on the bounded interval $t=R+O(1)$. Only angles in a range of length $O(1/R)$ contribute. Integrating in $\alpha$ gives \eqref{eq:disk}.
\end{proof}

We also need a finer estimate where the individual multiplicities matter. Let $\tau$ denote the divisor function and $\omega$ the number of distinct prime factors.
For each positive integer $l$ let $a_D(l)$ be the number of
roots of $z^2\equiv-D\pmod l$.

\begin{lemma}\label{lem:mult}
For $R\ge2$, fixed $k,C>0$ and any $\eps>0$,
\begin{equation}\label{eq:mult}
 r_Q(n)\lesssim \tau(n)^2\lesssim_\eps n^\eps,\qquad
 \sum_{\substack{n\ge1\\ |n-R^2|\le CR}}r_Q(n)^k\lesssim R\cL_R^{C_k}.
\end{equation}
Consequently, on any fixed disk $B$ and for $T\ge2$,
\begin{equation}\label{eq:fine}
 \|P_T k_y\|_{L^2(B)}^2\lesssim \cL_R^{C'}(1+T/R).
\end{equation}
\end{lemma}
\begin{proof}
Completing the square reduces the first estimate to counting
$u^2+Dv^2=l=4A_0 n$. For primitive pairs $v$ is invertible modulo $l$ and $u\equiv zv\bmod l$ with $z^2\equiv-D\bmod l$. Every nonzero vector of this congruence lattice has squared norm $u^2+Dv^2\ge l$ by divisibility. Stretching the second coordinate by $\sqrt D$ and packing disks gives $O(1)$ pairs per root.

The root count $a_D(l)$ is $O_D(2^{\omega(l)})$. At $p\nmid 2D$ each root lifts uniquely, by substituting $z+kp^j$ at the next power. At the remaining primes, for $j>\operatorname{ord}_p D$ a solution requires $\operatorname{ord}_p D=2s$ and $\operatorname{ord}_p z=s$. Division by $p^{2s}$ gives a unit equation with $p^s$ choices per reduced root. At $2$ there are at most four unit roots since for two odd roots one of their sum and difference has valuation one. Smaller exponents cost a fixed factor. The Chinese remainder theorem and a sum over common divisors whose squares divide $l$ give the first bound. The estimate for $\tau(n)$ follows by absorbing $j+1$ into $p^{j\eps/2}$ for large primes and allowing a fixed factor at each smaller prime.

We use the first two prime sum estimates of Mertens
\cite[p.~1]{GL} in the forms
\[
 \sum_{p\le t}\frac{\log p}p\lesssim\log t,\qquad
 \sum_{p\le t}\frac1p=\log\log t+O(1).
\]

For $n$ in the indicated interval, factors above $R^{1/8}$ have bounded total multiplicity. We group smaller factors greedily into products $\le R^{1/4}$. Each finished product except possibly the last exceeds $R^{1/8}$, so there are at most 25 groups for large $R$. Submultiplicativity bounds $\tau(n)^{2k}$ by a constant times $\sum_{d\mid n,\,d\le R^{1/4}}\tau(d)^{50k}$, using the largest divisor count among the groups. There are $O_C(R/d)$ multiples of each such $d$ in the interval, and
\[
 \sum_{d\le t}\tau(d)^K/d\le\prod_{p\le t}(1+2^K/p+O_K(p^{-2}))\lesssim_K\cL_t^{C_K}.
\]
Finally only $O(1+R/T)$ circles contribute at any point after smoothing. Each unweighted smoothed circle has supremum $O(T/R)$ and mass $O(1/R)$ in $B$. Cauchy--Schwarz over the contributing radii and \eqref{eq:mult} with $k=2$ give \eqref{eq:fine}.
\end{proof}

\subsection{Selecting circles}\label{sec:select}

The power of $\log R$ in \eqref{eq:fine} is harmless for a single circle sum. To compare many such sums we select a large part of the measure whose multiplicities admit a useful bound by small divisors. Fix
\[
 \rho=10^{-4},\qquad \delta=10^{-5},\qquad \zeta=\delta/1000,\qquad X=N^{\alpha_{\rm sieve}}
\]
where $\alpha_{\rm sieve}>0$ is sufficiently small. For primes above a fixed $P_0>2A_0D+2$ put $\chi_p=a_D(p)-1\in\{-1,1\}$. We need
\begin{equation}\label{eq:balance}
 \prod_{P_0<p\le X}(1+\chi_p/p)\lesssim 1 .
\end{equation}
Indeed consider squarefree $d$ supported above $P_0$. For each root $z$ modulo $d$, two of the $(\lfloor\sqrt d\rfloor+1)^2$ pairs of integers in $[0,\sqrt d]^2$ have the same value of $u-zv\bmod d$. Their difference gives $u^2+Dv^2=jd$ with $1\le j\le 1+D$. No prime of $d$ divides $v$, since it would divide $u$ and its square would divide $jd$. Thus the vector and $j$ recover $d$ and the root. Counting vectors gives $\sum_{d\le t}' a_D(d)\lesssim_D t$ over these integers. With $s=1+1/\log X$ we have
$\prod_{p>P_0}(1+a_D(p)p^{-s})=\sum_d' a_D(d)d^{-s}\lesssim_D \log X$.
Taking logarithms and using the two prime sums above gives \eqref{eq:balance}.

We use the upper bound of Ford and Halberstam's Brun--Hooley sieve
\cite[\S3, Theorem]{Ford}. We specify how the block parameters give
the required cutoff for a weighted count. Matthiesen
\cite[\S3, Lemma~3.2]{Matthiesen} also removes exceptional prime factors
in studying correlations of representation numbers. Here the two
arguments may differ by a fixed integer and the averaging segment
depends on the centers.
\begin{lemma}\label{lem:sieve}
Suppose in a finite nonnegative weighted count the weight satisfying all the bad conditions at primes dividing $d$ is $M\prod_{p\mid d}g_p+e_d$, for squarefree $d$ supported on a set of primes $\mathcal P$ up to $X$. Let $M\ge0$, $0\le g_p\le c<1$ and $g_p\le C/p$. Then the weight avoiding all bad conditions is
\[
 \lesssim M\prod_{p\in\mathcal P}(1-g_p)+\sum_{d\le X^K}|e_d|
\]
over such $d$, including 1, for a fixed $K$.
\end{lemma}
\begin{proof}
In each block $(X^{2^{-i-1}},X^{2^{-i}}]$, $i\ge0$, the sum of the $g_p$ is bounded by a constant $C_1$ and the survival product is bounded below. Truncate inclusion-exclusion at degree $2+2i$ to get a nonnegative upper bound by the alternating binomial identity. In the product of these upper bounds, each coefficient has modulus at most one and each modulus is at most $X^K$, $K=\sum_i(2+2i)2^{-i}$. In the main term the events are independent. In each block the excess over its survival product is at most $C_1^{3+2i}/(3+2i)!$ by the next truncation. These relative errors are summable.
\end{proof}

For fixed $\eta\in(0,1)$ retain a squared length $n$ if
\[
 p^J\nmid n\quad(p\le P_0),\qquad p^2\nmid n\quad(P_0<p\le X),
 \qquad\prod_{\substack{P_0<p\le X\\p\mid n}}p\le N^\zeta .
\]
Write $\mu^*,k_y^*,G_Y^*$ for the corresponding restrictions in \eqref{eq:mu} and its translates and convolutions. Put $b_n=r_Q(n)$ for retained $n$, zero otherwise.
\begin{lemma}\label{lem:retain}
For every $\eta\in(0,1)$ there exist $P_0$, $J$ and $\alpha_{\rm sieve}>0$ with $K\alpha_{\rm sieve}<\zeta$ for which the following estimates hold. On any fixed disk, uniformly for $N\le|y|\le N^{1+\rho}$ and $L=N^{1/10}$,
\begin{equation}\label{eq:retain}
 P_L k_y=V^{-1}+o(1),\qquad P_L k_y^*\ge(1-\eta)/V .
\end{equation}
For $1\le n\le10N^{2+2\rho}$,
\begin{equation}\label{eq:major}
 b_n\lesssim\prod_{\substack{P_0<p\le X\\\chi_p=-1}}\ind_{p\nmid n}
 \sum_{\substack{d\mid n,\ d\le N^\zeta\\ d\ \mathrm{squarefree}\\
 p\mid d\ \Rightarrow\ P_0<p\le X,\ \chi_p=1}}1 .
\end{equation}
\end{lemma}
\begin{proof}
Applying \eqref{eq:disk} to the smoothing kernel costs $O(N^{-1/3}L^3)=O(N^{-1/30})$ per residue class. For $p\le P_0$ the fraction of pairs with $p^J\mid Q$ is $O(p^{-J/2})$. Indeed one of $(1,0),(0,1),(1,1)$ has unit value by primitivity. With this first basis vector and the second coordinate fixed, we can complete the square modulo $p^J$. The linear change costs at most two preimages, and all roots of $z^2\equiv z_0^2\bmod p^J$ are congruent to $\pm z_0$ modulo $p^{\lceil J/2\rceil}$ by factoring.

Above $P_0$ there are $O(p)$ zeros modulo $p$ with only the origin singular. Each nonsingular zero has $p$ lifts modulo $p^2$ and the origin has $p^2$, giving loss $O(p^{-2})$. The indicator of failure of the product condition is at most the logarithm of the product divided by $\zeta\log N$. Its relative cost in the main term is $O(\sum_{p\le X}(\log p)/p)/(\zeta\log N)=O(\alpha_{\rm sieve}/\zeta)$. By taking $P_0$ large, then $J$ large and finally $\alpha_{\rm sieve}$ small, we keep the total main term loss below $\eta/2$. The error is $O((C_{P_0,J}+X^5)N^{-1/30})=o(1)$.

A prime of sign $-1$ dividing $Q$ divides both coordinates, contradicting retention. A prime of sign $+1$ in the product occurs at most once and contributes at most two root choices in the proof of Lemma~\ref{lem:mult}. Expanding these factors of two gives the divisor sum. The remaining primes have bounded total multiplicity by the bound on $n$ and the first condition.
\end{proof}

\section{Second moments of circle sums}\label{sec:energy}

\begin{proposition}\label{prop:energy}
Let $B$ be a fixed disk, $T_N=N^{2.02}$, and $Y$ measurable of area $m\le1$. For large $N$ and some fixed $\gamma>0$,
\begin{align}
 \|P_{T_N}G_Y^*\|_{L^2(B)}^2&\lesssim m^{4/3}+N^{-\gamma}m
 &&(Y\subset\{N\le|y|\le N^{1+\rho}\}),\label{eq:first}\\
 \|G_Y\|_{L^2(B)}^2&\lesssim \cL_N^C m^{1.48}+N^{-40}m
 &&(Y\subset E\cap\{N\le|y|\le 2N\}).\label{eq:second}
\end{align}
In \eqref{eq:second} we assume $G_E$ essentially bounded.
\end{proposition}

The two estimates have different sources of difficulty. Near a tangency the Jacobian of the intersection of two circles can be arbitrarily small. We integrate in the distance between their centers to control that singularity, which suffices for \eqref{eq:second}. For \eqref{eq:first} the difficulty persists even for transverse intersections. The average of a product of two multiplicities must stay bounded over a very thin region of the integer plane. Short integer relations between the two squared radii determine how to take this average.

For example, when two centers $y,z$ almost coincide, the relevant squared radii $n=|x-y|^2$ and $l=|x-z|^2$ satisfy
\[
 l-n=|z|^2-|y|^2-2x\cdot(z-y).
\]
On a fixed disk this leaves just one possible integer difference if $|z-y|$ is small enough. On the line $l-n=I$ a prime dividing $I$ sees the same residue in both coordinates. We therefore average along the line first, keeping the dependence on $I$, and then average over the positions of $z$ which permit this difference. More general relations $al-bn=I$ require a further average over $I$ when many levels are present.

\subsection{Intersections and strips}

We may enlarge $B$ to a disk centered at zero. For nonnegative weights $c_n$ and bounded compactly supported $F\ge0$ we have
\begin{align}
 \left\|\sum_{n\ge1} c_n\sigma_{\sqrt n}*F\right\|_{L^2(B)}^2
 &=\iint F(y)F(z)K_c(y,z)\dd y\dd z,\notag\\
 K_c(y,z)&=\frac1{4\pi^2}\sum_{n,l\ge1} c_nc_l
 \sum_{\substack{x\in B\\|x-y|^2=n,\ |x-z|^2=l}}
 \frac1{|\det(x-y,x-z)|}.\label{eq:kernel}
\end{align}
Indeed the map $(x,\alpha,\alpha')\mapsto (x-\sqrt n e_\alpha,x-\sqrt l e_{\alpha'})=(y,z)$ has absolute Jacobian $|\det(x-y,x-z)|$, by subtracting the two components. Collinear directions form a null set and their images satisfy $|y-z|=|\sqrt n\pm\sqrt l|$. Elsewhere apply change of variables on the two branches and sum by positivity. Write $K_0$ for unit weights and $K_*$ for the weights $b_n$ in \eqref{eq:major}. Angular weights cost at most $\|w\|_\infty$ per factor after including the corresponding multiplicities.

\begin{lemma}\label{lem:strip}
In a parallelogram
\[
 |n-n_0|\le CR,\qquad |l-l_0-\lambda(n-n_0)|\le CW
\]
put $U=\min_{(a,b)\in\Z^2\setminus\{0\}}(|a|W+R|a\lambda-b|)$.
Then $U\lesssim\sqrt{RW}$. For a primitive minimizer, $al-bn$ has $O(1+U)$ integer levels, each with $O(1+RW/U)$ points. For $d\le cU$ each residue class of the two coordinates modulo $d$ has count equal to the area divided by $d^2$ times $1+O(d/U)$.
\end{lemma}
\begin{proof}
For $W\le R$, two of the multiples of $\lambda$ with indices $0$ through $\lceil\sqrt{R/W}\rceil$ differ by at most $\sqrt{W/R}$ modulo one. Their index difference gives the first coordinate $a$ in the bound on $U$. For $W>R$ the pair $(0,1)$ suffices. The level varies by $O(U)$. In coordinates scaling the parallelogram to a unit square the step $(a,b)$ has length comparable to $U/(RW)$, proving the line count. We complete the step to an integer basis of determinant one and subtract a multiple of the step to reduce the parallel component of the second vector. The perpendicular component in scaled coordinates is $O(1/U)$ by the determinant. Since $U/(RW)\lesssim1/U$, cells for a residue class have scaled diameter $O(d/U)$. Only a boundary layer of this thickness affects the count.
\end{proof}

By symmetry take $r=|y|\ge s=|z|\ge r^{.999}$, as holds in both ranges of Proposition~\ref{prop:energy} even after smoothing. Write $H=|z-y|$ and rotate to $y=(r,0)$, $z=(\lambda r,d_0)$. In the region $|d_0|>C_0H/r$ with $C_0$ sufficiently large, the determinant is comparable to $r|d_0|$. Expanding the squares gives
\begin{equation}\label{eq:trans}
 |n-r^2|\lesssim r,\qquad |l-s^2-\lambda(n-r^2)|\lesssim |d_0| .
\end{equation}
Indeed $|1-\lambda|\le H/r$. Here $R=r,W=|d_0|$ in Lemma~\ref{lem:strip}. The step $(1,1)$ gives $U\lesssim H\lesssim r|d_0|$, and for the minimizer $|a-b|\le |a|H/r+|a\lambda-b|\lesssim U$. Thus for small $U$ the minimizer is $\pm(1,1)$ and $U\asymp H$. We obtain
\begin{equation}\label{eq:transbound}
 K_0\lesssim 1+1/U\lesssim 1+1/H .
\end{equation}
Against $0\le F\le1$ of mass $m\le1$ this costs $O(\sqrt m)$ by splitting at $H=\sqrt m$.

\subsection{Near tangencies}

In the remaining region the line of centers passes within $C_0$ of the original origin. We use the foot of the perpendicular from zero as coordinate origin and orient the line from $y$ to $z$. Then $y=(t,0)$, $z=(t+H,0)$ with $t=-r+O(1/r)$, $|t+H|=s+O(1/s)$. The sign of $t$ follows from $s\le r$. For $x=(u,v)\in B$, $|u|,|v|\lesssim1$. Subtraction eliminates $v$ and gives, with $j=l-n$,
\begin{equation}\label{eq:par}
 j=H^2+2H(t-u),\qquad n=P_H(j)+v^2,\qquad
 P_H(j)=\frac{(j-H^2)^2}{4H^2}.
\end{equation}
The determinant is $H|v|$ (Figure~\ref{fig:foot}). There is no term for $H<c/r$ with $c$ small, since then $0<|j|<1$. We split into dyadic ranges $|v|\asymp\beta$ up to a fixed constant and write $K_\beta$ for the corresponding part of $K_0$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.04]
\draw[->] (-4.6,0)--(4.1,0);
\draw[thick] (-4,0) node[below] {$y$} -- (.65,1.6) node[above] {$x=(u,v)$} node[midway,above left] {$\sqrt n$} -- (2.8,0) node[midway,above right] {$\sqrt l$} node[below] {$z$};
\draw[dashed] (.65,1.6)--(.65,0) node[below] {$u$} node[midway,right] {$|v|$};
\draw (.65,.15)--(.8,.15)--(.8,0);
\draw[<->] (-4,-.62)--(2.8,-.62) node[midway,fill=white] {$H$};
\foreach \x/\y in {-4/0,2.8/0,.65/1.6} \fill (\x,\y) circle (1.5pt);
\end{tikzpicture}
\caption{The determinant equals twice the area of the triangle. Fixing $j$ fixes the altitude line, so the excess $n-P_H(j)$ is the square of the height.}\label{fig:foot}
\end{figure}

\begin{lemma}\label{lem:par}
For $H\ge1$ let $V_1=\min_{(q,b)\in\Z^2\setminus\{0\}}(|q|+|qt-bH|)$. Then
\begin{equation}\label{eq:parcount}
 V_1\lesssim\sqrt H,\qquad K_\beta\lesssim\beta+1/V_1+V_1/(H\beta).
\end{equation}
The same numerator bound after multiplication by $H\beta$ counts all pairs with $|j-H^2-2Ht|\lesssim H$ and $|n-P_H(j)|\lesssim\beta^2$.
\end{lemma}
\begin{proof}
The minimum bound follows by pigeonholing as before. Bounded $H$ gives $O(1)$ pairs. Otherwise take a primitive minimizer with $q>0$. Since $P_H'$ differs from $t/H$ by $O(1/H)$, the integer $qn-bj$ takes $O(V_1)$ levels $I$. At each level $j$ belongs to one residue modulo $q$ and
$|qP_H(j)-bj-I|\lesssim q\beta^2$. If $V_1$ exceeds a sufficiently large multiple of $q$, the derivative has magnitude comparable to $V_1/H$, giving length $O(Hq\beta^2/V_1)$ per level. Otherwise $q\asymp V_1$. If $I_*$ is the vertex value of $qP_H(j)-bj$, completing the square bounds the allowed length by
\begin{equation}\label{eq:vertex}
 \lesssim H\min\left(\beta,\frac{\sqrt q\,\beta^2}{\sqrt{|I-I_*|}}\right).
\end{equation}
Apart from a nearest integer, the inverse square roots sum to $O(\sqrt{V_1})$. Dividing the lengths by $q$ and allowing $O(1)$ endpoints per level gives $O(H\beta^2+H\beta/V_1+V_1)$ pairs.
\end{proof}

For small $\beta$ the last term in \eqref{eq:parcount} is too large. We fix $y$ and restrict $H,s$ to dyadic ranges, using the same letters for their sizes in estimates. In polar coordinates for $z$ about $y$ only angles within $O(1/r)$ of the inward direction contribute. For a fixed such angle, $t$ is fixed and the distance ranges over a bounded number of intervals of total length $O(M_0)$, $M_0=\min(H,s)$, by the formula for $|t+H|$. For $n=r^2+O(r)$ a necessary condition is
\begin{equation}\label{eq:phase}
 \dist((\sqrt n-H)^2,\Z)\lesssim \Delta,\qquad \Delta=(H/r)\beta^2.
\end{equation}
Indeed replacing $u-t=\sqrt{n-v^2}$ by $\sqrt n$ costs $O(\Delta)$ in $j$. Each $n$ allows only boundedly many $l$.

Let $J_1$ count the integers $n$ satisfying \eqref{eq:phase} in this range and let $\mathcal M$ be integration in the distance variable on the intervals divided by $M_0$. Then
\begin{align}
 \mathcal M J_1&\lesssim r\Delta,\notag\\
 \mathcal M[J_1(J_1-1)]&\lesssim r\Delta\big[(r+r\cL_r/M_0)\Delta+r/s+r/(sM_0)\big].
 \label{eq:moment}
\end{align}
In fact the derivative of the phase has magnitude comparable to $s$ since $||r-H|-s|\lesssim1$. Each condition has normalized measure $O(\Delta(1+1/(sM_0)))=O(\Delta)$ as $H\gtrsim1/r$ and $s\asymp r$ for small $H$. For $n,n+k$ with $1\le k\lesssim r$ the difference phase is affine of slope comparable in magnitude to $k/r$. Its distance to an integer is $O(\Delta)$ on $O(1+M_0k/r)$ intervals of length $O(r\Delta/k)$. On each use the single phase estimate including its endpoint error $O(\Delta/s)$ before normalization. This bounds the normalized intersection by
$O(\Delta(1+r/(M_0 k))(\Delta+k/(rs)))$.
Upon summation, the four terms inside the brackets in \eqref{eq:moment} come respectively from $\sum_{k\lesssim r}\Delta$, $\sum_{k\lesssim r}r\Delta/(M_0 k)$, $\sum_{k\lesssim r}k/(rs)$ and $\sum_{k\lesssim r}1/(sM_0)$.

Returning to area costs the factor $O(HM_0/r)$. For $0\le F\le1$ of mass $m\le1$, the bound $K_\beta\lesssim J_1/(H\beta)$ and the first moment give
\begin{equation}\label{eq:one}
 \int_{J_1=1}K_\beta F\dd z
 \lesssim\min\left(\frac m{H\beta},\frac{\beta HM_0}r\right)\le\sqrt{mM_0/r}.
\end{equation}
On $J_1\ge2$ use $J_1^2\le2J_1(J_1-1)$ to get
\begin{equation}\label{eq:two}
 \int_{J_1\ge2}K_\beta^2\dd z
 \lesssim \frac{HM_0}r\beta^2(1+\cL_r/M_0)+\frac{M_0}s+\frac1s .
\end{equation}
These integrals are on the specified ranges. For $H\le1$ or $\beta\le H^{-1/2}$ they give $O(\cL_r^C\sqrt m)$ against $F$ by Cauchy--Schwarz. Otherwise \eqref{eq:parcount} is bounded. Below $\beta=r^{-100}$ sum $\beta HM_0/r$ directly by the first moment, costing $O(r^{-99})$ per distance range. Summing the remaining logarithmically many ranges and using \eqref{eq:transbound} yields
\begin{equation}\label{eq:unit}
 \int_{r^{.999}\le s\le r} K_0(y,z)F(z)\dd z\lesssim \cL_r^C\sqrt m+r^{-90}.
\end{equation}

\subsection{The estimate without smoothing}

The unweighted bound saves a half power of $m$, and we need a saving of $0.48$. Interpolation with the $k$th moment retains a fraction $(k-1)/(k+1)$ of that gain, so we take $k=49$.
For $Y$ in \eqref{eq:second}, denote the convolutions of $\ind_Y$ with circle sums of weights $1$ and $r_Q(n)^{49}$ by $G^0_Y$ and $Z$, respectively. By symmetry in \eqref{eq:kernel} and \eqref{eq:unit},
\[
 \int_B(G^0_Y)^2\lesssim \cL_N^C m^{3/2}+N^{-89}m,\qquad \int_B Z\lesssim\cL_N^C m .
\]
The latter follows by \eqref{eq:mult} and the $O(1/N)$ mass of each relevant circle on $B$. Pointwise H\"older gives $G_Y\lesssim (G_Y^0)^{48/49}Z^{1/49}$. Since $G_Y\le G_E$ is essentially bounded,
\[
 G_Y^2\lesssim G_Y^{49/25}\lesssim ((G_Y^0)^2)^{24/25}Z^{1/25}.
\]
A second application of H\"older, this time in $x$, gives the exponent $1+(1/2)(24/25)=1.48$, as required in \eqref{eq:second}.

\subsection{Averaging both squared radii}

For \eqref{eq:first} put $T=T_N$ and $F=P_T\ind_Y$, so $0\le F\le1$ and $\int F=m$. By symmetry it suffices for every fixed $y$ with $N-1/T\le r\le N^{1+\rho}+1/T$ to prove
\begin{equation}\label{eq:row}
 \int_{r^{.999}\le s\le r} K_*(y,z)F(z)\dd z\lesssim m^{1/3}+r^{-\gamma}.
\end{equation}
Here and below $\gamma$ denotes a positive constant which may decrease. By \eqref{eq:mult}, $K_*\lesssim_\eps r^\eps K_0$. Thus \eqref{eq:unit} permits discarding a set of $z$ of area $O(r^{-c})$ for any fixed $c>0$, by choosing $\eps$ sufficiently small. We use this comparison only on terms with a power saving.

\begin{lemma}\label{lem:prod}
Suppose in a parallelogram of area $A$ each residue class modulo $d\le N^{3\zeta}$ has count $(A/d^2)(1+O(d/U_0))$ with $U_0\gtrsim r^{\delta/2}$. Then the sum of $b_nb_l$ over its integer points with $1\le n,l\le10N^{2+2\rho}$ is $O(A)$.
\end{lemma}
\begin{proof}
We majorize on the indicated range by \eqref{eq:major}, then extend the count to the parallelogram. The two divisor sums impose $d\mid n,e\mid l$ with $d,e\le N^\zeta$. At the same time we must forbid $p\mid nl$ at primes of sign $-1$. Here and below signs refer only to $(P_0,X]$. For a squarefree product $j$ of these primes the simultaneous bad conditions have density $\prod_{p\mid j}(2/p-1/p^2)$ relative to the divisibilities, by the Chinese remainder theorem. In Lemma~\ref{lem:sieve} we use modulus $[d,e]j\le N^{3\zeta}$ for $j\le X^K$. The error per triple is $O(AN^{3\zeta}/U_0)$ by summing over residues. There are at most $N^{3\zeta}$ triples, giving $o(A)$. Extending the positive divisor sums in the main term bounds it by a constant times
\[
 A\prod_{\chi_p=-1}(1-1/p)^2\prod_{\chi_p=1}(1+1/p)^2\lesssim A
\]
by \eqref{eq:balance}.
\end{proof}
In particular \eqref{eq:trans} gives $K_*\lesssim1$ when $U\ge r^{\delta/2}$, by Lemma~\ref{lem:strip}.

\subsection{Curvature when there is no short relation}

Near tangency we can discard $H\le r^{.4}$ since the angular restriction bounds its area by $O(r^{-.2})$. Suppose first $V_1\ge r^\delta$. The term $V_1/(H\beta)$ in \eqref{eq:parcount} explains the division at height $H^{-1/2}$. Above this height by a small power of $r$, that term is small. Below it, even a single intersection can be expensive. At large distances the intermediate heights are too small for
direct counting and too large for averaging over the smoothing
disk. Curvature forces the admissible points onto short line
segments in this range. With $b_*=r^{\delta/10}H^{-1/2}$, the
four estimates after division by $H\beta$ are as follows.
\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Range & Method & Bound or saving\\
\midrule
$\beta\ge b_*$ & Tangent strips & $O(\beta)$ or a power saving\\
$\beta<b_*,\ H\le r^{.96}$ & Moment bounds & $M_0/s\le r^{-.039}$\\
$r^{-.54}\le\beta<b_*,\ H>r^{.96}$ & Collinearity & $H^{-.6}/\beta\le r^{-.036}$\\
$\beta<\min(r^{-.54},b_*),\ H>r^{.96}$ & Disk average & $O(r^{-.018})$ per range\\
\bottomrule
\end{tabular}
\end{center}
The last range explains the resolution $T=N^{2.02}$.
Section~\ref{sec:tail} needs $N^{1+\rho+\eps}/\sqrt T=o(1)$,
so the exponent must exceed $2+2\rho+2\eps$. In the opposite
direction the disk average below costs at most a constant times
\[
 r^{-.54}\sqrt{HT/(rs)}\big(1+\sqrt{T/(rs)}\big).
\]
For $H\le2r$, $s\ge r^{.999}$ and $T\le r^{2.021}$ the exponent
is at most $-.54+.511+.011=-.018$. Thus $2.02$ leaves room
at both ends for small $\eps$.

\paragraph{Heights above $r^{\delta/10}H^{-1/2}$.}
For $\beta\ge r^{-\delta/10}$ we divide the $j$ interval into $O(1+\beta^{-2})$ pieces of length $O(H\beta^2)$. Replacing $P_H$ by its tangent on each costs $O(\beta^4)$. The containing parallelograms have $R=H\beta^2$ and $W=\beta^2$ in Lemma~\ref{lem:strip}. Their minimum is comparable to $\beta^2 V_1$ since the slope differs from $t/H$ by $O(1/H)$. The coordinate change $(j,n)\mapsto(n,n+j)$ preserves the residue estimate. Lemma~\ref{lem:prod} applies with $U_0\gtrsim r^{.8\delta}$. Each area is $O(H\beta^4)$ so the total after division by $H\beta$ is $O(\beta)$, summable. For $r^{\delta/10}H^{-1/2}\le\beta<r^{-\delta/10}$ each term of \eqref{eq:parcount} saves a power since $V_1\lesssim\sqrt H$.

\paragraph{Lower heights at moderate distances.}
For $\beta<r^{\delta/10}H^{-1/2}$ and $H\le r^{.96}$, equations \eqref{eq:one} and \eqref{eq:two} give a power saving as $M_0\le r^{.96}$ and $s\ge r^{.999}$. The first moment suffices below $r^{-100}$. In each case a fixed power saving allows the factors $O_\eps(r^\eps)$ for multiplicities and a logarithmic number of ranges.

\paragraph{Collinearity at large distances.}
Let $H\ge r^{.96}$ and $r^{-.54}\le\beta<r^{\delta/10}H^{-1/2}$. We divide the $j$ range into pieces of length $D_1=H^{.6}$. In each piece all the integer points within $O(\beta^2)$ vertically of the parabola are collinear. Indeed subtracting a tangent from the ordinates bounds twice the area of any triangle by
\[
 O(D_1^3/H^2+D_1\beta^2)=o(1),
\]
and this doubled area is an integer. Pieces with at most one point contribute $O(H^{.4})$ points. In the others the abscissas are distinct for large $r$, and the line has reduced slope $b/q$, $1\le q\le D_1$. The secant estimate at any of its counted points gives
\[
 |P_H'(j)-b/q|\lesssim D_1/H^2+\beta^2/q .
\]
Since $|P_H'(j)-t/H|\lesssim1/H$, we get $r^\delta\le V_1\lesssim q+r^{\delta/5}$ and hence $q\gtrsim r^\delta$.

All slopes now lie within $O(1/H)$ of $t/H$. For $q\asymp Q_1$ there are $O(1+Q_1^2/H)$ such slopes by separation of reduced fractions. Across all pieces for one slope the levels $qn-bj$ lie within
\[
 O(q\beta^2+qD_1^2/H^2+H^2\beta^4/q)=O(1)
\]
of the vertex value of $qP_H(j)-bj$. This follows by squaring its derivative and multiplying by $H^2/q$. Thus there are $O(1)$ lines per slope and each has $O(1+H\beta/Q_1)$ points by \eqref{eq:vertex}. Summing dyadically bounds the total by
\[
 \lesssim H^{.4}+\cL_r[1+H^{.2}+H\beta(r^{-\delta}+H^{-.4})].
\]
Division by $H\beta$ saves a power since $H^{-.6}/\beta\le r^{-.036}$.

\paragraph{Heights below $r^{-.54}$ at large distances.}
Here we use the smoothing in $F$. For each $z_0\in Y$ we average in the disk $|z-z_0|\le1/T$ with density bounded by $CT^2$. Write $H_0=|z_0-y|$. If any admissible $z$ occurs then $H_0\asymp H$ and $||r-H_0|-s|\lesssim1$. Set
\[
 b_0^2=\frac{rs}{HT}.
\]
Since $r^{2.019}\le T\le r^{2.021}$ for large $N$, we have $r^{-.52}\lesssim b_0\lesssim r^{-.48}$. For each counted pair \eqref{eq:phase} with its specific $l$ gives
\[
 |l-(\sqrt n-H_0)^2|\lesssim s/T=(H/r)b_0^2,
\]
by the derivative estimate and $\beta\le b_0$. Squaring $j-H_0^2=-2H_0\sqrt n+O((H/r)b_0^2)$ gives $|n-P_{H_0}(j)|\lesssim b_0^2$, with $j$ within $O(H_0)$ of $H_0^2-2rH_0$. Lemma~\ref{lem:par} with parameter $-r$ bounds the number by $O(Hb_0(1+H^{-1/2}/b_0))$, using only $1\le V_1\lesssim\sqrt{H_0}$ for this new minimum.

For each pair the fraction of the disk satisfying the phase condition for its particular $l$ is $O(TH\beta^2/(rs))=O((\beta/b_0)^2)$, since the radial derivative has magnitude comparable to $s$ and each arc inside the disk has length $O(1/T)$. Dividing by $H\beta$ gives an average at most
\[
 C\frac{\beta}{b_0}(1+H^{-1/2}/b_0).
\]
As $H^{-1/2}/b_0=\sqrt{T/(rs)}\le r^{.011}$, summing over $\beta<r^{-.54}$ saves a power even after the weights and dyadic ranges. Integration in $z_0$ costs $m\le1$.

\subsection{The location of short relations}\label{sec:short}

It remains to treat $U<r^{\delta/2}$ in \eqref{eq:trans} and $V_1<r^\delta$ near tangency. Denote the dyadic size of the applicable minimum by $W$, and put $W_+=\max(1,W)$. We choose one primitive minimizer for each pair, breaking ties in a fixed order. In both cases we obtain coprime integers $a\ge1,b\ne0$ with
\begin{align}
 al-bn=I,\quad |I-I_0|&\lesssim W,\quad I_0=as^2-br^2,\label{eq:levels}\\
 |a-b|&\lesssim W,\qquad |az-by|\lesssim W .\label{eq:disks}
\end{align}
For \eqref{eq:trans} we take the minimizing step with positive first coordinate, possible since $U<r$. The bounds follow from $|a||d_0|+r|a\lambda-b|\lesssim W$ and the bound on $|a-b|$ preceding \eqref{eq:transbound}. Near tangency write the minimizer as $(q,-a)$, $q\ge1$, and take $b=a-q$. Then $al-bn=qn+aj$. Since $H>r^{.4}$ and $|aH-qr|\lesssim W$, we have $a\asymp qr/H>0$. The longitudinal component of $az-by$ is $qt+aH$ and its perpendicular component is $O(q)$ by the distance of the line from zero. In both cases $as\gg W$ excludes $b=0$, and expanding the squared distances gives \eqref{eq:levels}.

For fixed $y$ the possible $z$ lie in disks about $(b/a)y$ of radius $CW/a$. For $a\asymp A$ their total area is
\begin{equation}\label{eq:area}
 \lesssim W^2W_+/A
\end{equation}
by counting $O(AW_+)$ choices. A geometric sum together with \eqref{eq:unit} allows us to discard $a>r^{10\delta}$ or $W<r^{-\delta}$. In the transverse case discard $|d_0|<r^{-.4}$ as well, since each disk contributes area $O((W/a)r^{-.4})$ to this strip. Near tangency we now have $H\gtrsim r^{1-10\delta}$.

We may exclude $|I_0|\le CW_+$ with $C$ large enough to rule out $I=0$. In each disk the radial derivative of $I_0$ about the origin has size $2as$ and the arc length at a fixed radius is $O(W/a)$. The area discarded is $O(W_+^2/(a^2r^{.999}))$, summably small over the remaining indices.

Near tangency we can also drop $\beta<r^{-100\delta}$. For fixed $a,b$ the condition $|aH-qr|\lesssim W$ gives an interval of length $O(W/a)$. For each of $O(r)$ values of $n$ and each allowed angle, \eqref{eq:phase} holds on length $O(\Delta(W/a+1/s))$ by the derivative estimate. The angular width $O(1/r)$ and the area factor $H$ enter the numerator, and the determinant contributes $H\beta$ in the denominator. Thus the integral of $K_\beta$ is at most $C(H/r)\beta(W/a+1/s)$. The geometric tail in $\beta$ absorbs $O(r^{11\delta})$ choices of $a,b$, logarithmically many ranges and the multiplicities.

\subsection{Averages on a line and over its levels}

For $I\ne0$ set $B_1=\prod_{P_0<p\le X,\,p\mid ab}p$ and
\[
 D_{a,b}(I)=
 \prod_{p\mid B_1}\frac{1+\chi_p\ind_{p\mid I}}{1+\chi_p/p}
 \prod_{\substack{P_0<p\le X\\p\nmid ab,\ p\mid I}}(1+4/p).
\]
The first product records exactly the primes where one of the two coordinates is fixed modulo $p$ on the line. Its average over $I$ will cancel the denominator.

\begin{lemma}\label{lem:line}
On a segment of $al-bn=I$ of length $L$ in units of the step $(a,b)$, the relevant positive indices in the range of \eqref{eq:major} satisfy
\begin{equation}\label{eq:line}
 \sum b_nb_l\lesssim L D_{a,b}(I)+r^{.1}.
\end{equation}
\end{lemma}
\begin{proof}
We parametrize by $(n,l)=(n_0+at,l_0+bt)$ for integer $t$. As in Lemma~\ref{lem:prod}, we expand both divisor sums in \eqref{eq:major}. A prime of negative sign forbidding every residue makes the count zero. Otherwise the forbidden fraction is at most $2/p$. For each triple $d,e,j$ the count of any list of classes modulo $[d,e]j$ differs from $L$ times the density by $O(N^{3\zeta})$. Lemma~\ref{lem:sieve} and the expansion thus cost total error $O(N^{6\zeta})\ll r^{.1}$.

After extending the positive divisor sums in the main term, the Chinese remainder theorem gives the product of local averages of $W_p(n)W_p(l)$ times $L$, where $W_p(z)=1+\chi_p\ind_{p\mid z}$. For uniform $t$ modulo $p\mid B_1$ one coordinate is fixed, zero exactly if $p\mid I$, and the other uniform. The local average divided by $(1+\chi_p/p)^2$ is the corresponding factor in the first product of $D_{a,b}$. When $p\nmid ab$ the two roots coincide exactly if $p\mid I$. The numerator is $1+2\chi_p/p+\ind_{p\mid I}/p$, giving ratio at most one if $p\nmid I$ and at most $1+4/p$ otherwise. The product of the normalizing factors is bounded by \eqref{eq:balance}.
\end{proof}

Define
\[
 F_0(I)=\prod_{p\mid I}(1+4/\sqrt p),\qquad
 Z_0=\max\big(\{1\}\cup\{F_0(I):0<|I|,\ |I-I_0|\le CW_+\}\big)
\]
with a fixed enlargement of the range in \eqref{eq:levels}. Since $|ab|\lesssim A(A+W_+)$, absorption of bounded factors at large primes gives
\begin{equation}\label{eq:crude}
 D_{a,b}(I)\lesssim_\eps (AW_+)^\eps Z_0
\end{equation}
in this range.
\begin{lemma}\label{lem:level}
For $W\ge2$, $a\le W^{20}$ and an interval $\mathcal I$ of length $L\ge W^{1/2}$ in this range,
\begin{equation}\label{eq:avg}
 L^{-1}\sum_{0\ne I\in\mathcal I} D_{a,b}(I)\lesssim 1+W^{-.03}Z_0 .
\end{equation}
For any fixed positive integer $k$ and each remaining disk $\mathcal B$ of \eqref{eq:disks}, without the two extra restrictions on $W,a$,
\begin{equation}\label{eq:z0}
 \int_{\mathcal B}Z_0^k\dd z\lesssim_k (W/a)^2 W_+ .
\end{equation}
\end{lemma}
\begin{proof}
We expand the second product of $D_{a,b}$ into $\sum_{d\mid I}c_d$ over squarefree $d$ prime to $B_1$, $0\le c_d\le4^{\omega(d)}/d$. Terms with $d>W^{.1}$ cost at most $W^{-.05}F_0(I)$ before the first product. That product costs $O_\eps(W^\eps)$ as $a\le W^{20}$. Denote it by $A_1(I)$. For each smaller $d$, expand its numerator over $e\mid B_1$ with coefficients of magnitude one. Counting multiples of $de$ with error $O(1)$ even when excluding zero gives
\[
 \sum_{\substack{0\ne I\in\mathcal I\\d\mid I}} A_1(I)=
 \frac{L\prod_{p\mid B_1}(1+\chi_p/p)}{d\prod_{p\mid B_1}(1+\chi_p/p)}+O_\eps(W^\eps).
\]
Indeed the divisor count and inverse denominator together cost $O_\eps(W^\eps)$. Now $\sum c_d/d\lesssim1$ by an Euler product, and $c_d\le1$ so the averaged error is $O_\eps(W^{.1+\eps}/L)$. This proves \eqref{eq:avg}.

On the disk $I_0$ ranges over an interval of length $O(sW)$ with $s$ comparable throughout. The radial derivative $2as$ bounds the area for each unit interval by $CW/(a^2s)$. We bound the maximum to the $k$th power by a sum over $O(W_+)$ offsets from $\lfloor I_0\rfloor$. It suffices to bound the mean of $F_0(I)^k$ on intervals of length comparable to $sW\gtrsim r^{.999-\delta}$, excluding zero and with $|I|\le r^3$. Its expansion has squarefree divisor terms bounded by $C_k^{\omega(d)}d^{-1/2}$. For $d\le r^{.1}$ the fraction of multiples is $O(1/d)$ and the Euler product converges. The larger divisors contribute at most
\[
 r^{-.025}\prod_{p\mid I}(1+C_kp^{-1/4})=O_k(1)
\]
pointwise since the product is $O_{k,\eps}(|I|^\eps)$. This gives \eqref{eq:z0}.
\end{proof}

\subsection{Summing the short relations}\label{sec:sumshort}

In the transverse strip the step estimate of Lemma~\ref{lem:strip} bounds $L$ in \eqref{eq:line} by $Cr|d_0|/W$. Dividing by the determinant gives, apart from an additive $O(W_+r^{.1}/(r|d_0|))=O(r^{-.49})$,
\begin{equation}\label{eq:levelsum}
 K_*\lesssim \frac1W\sum_{\substack{I\ne0\\ |I-I_0|\le CW}}D_{a,b}(I).
\end{equation}
Near tangency we apply \eqref{eq:line} to the intervals in $j$ on $qn+aj=I$ with step of magnitude $q=a-b$ in $j$. The additive errors are $O(W_+r^{.1}/(H\beta))$ per dyadic height. Their sum saves a power since $H\gtrsim r^{1-10\delta}$ and $\beta\ge r^{-100\delta}$. In the monotone case of Lemma~\ref{lem:par}, the length per level divided by $qH\beta$ is $O(\beta/W)$, giving \eqref{eq:levelsum} after summation.

To see what happens when the derivative vanishes, consider opposite centers $y=(-H/2,0)$ and $z=(H/2,0)$ with $H$ large. The minimum $V_1$ is $2$, attained at $(q,-a)=(2,-1)$, since odd $q$ cost at least $H/2$. Here $b=-1$, so the level fixes the sum of the squared radii. By \eqref{eq:par},
\[
 I=n+l=\frac{H^2}{2}+\frac{j^2}{2H^2}+2v^2,
 \qquad j=l-n\equiv I\pmod 2 .
\]
For instance, take $H^2=4M^2-1/4$ for a large integer $M$. On the nearest level $I=2M^2$, equal radii $M$ give $|v|=1/4$. For every prime $P_0<p\le X$ dividing $M$, the indices $n=M^2-j/2$ and $l=M^2+j/2$ vanish together modulo that prime exactly when it divides $j$. This is the dependence recorded by $D_{1,-1}(2M^2)$. The geometry determines how much of the line we can average over. For even $j$ the height satisfies
\[
 v^2=\frac1{16}-\frac{j^2}{4H^2}.
\]
Thus at heights $|v|\asymp\beta\ll1/4$, the admissible $j$ lie within $O(H\beta^2)$ of $\pm H/2$. After division by $H\beta$ in \eqref{eq:kernel} the length contributes only $O(\beta)$, before the arithmetic weight and endpoint error of \eqref{eq:line}. If instead the excess $I-H^2/2$ is comparable to $\beta^2$, the two endpoints lie only $O(H\beta)$ apart and the same bound becomes $O(1)$. We track the distance from the vertex value to the nearest integer as the centers vary. This keeps the cost of summing the heights dependent on the centers instead of paying a factor $\log r$ for every pair.

In the remaining case $q\asymp W$, $W\gtrsim1$. Completing the square in $qP_H(j)+aj$ gives vertex value $I_*=-abH^2/q$. Put
\[
 Z_1=1+\log^+(1/\dist(I_*,\Z))
\]
in this case and $Z_1=1$ otherwise. Integral vertex values form a null set. On any disk $\mathcal B$ of \eqref{eq:disks} for this case,
\begin{equation}\label{eq:z1}
 \int_{\mathcal B} Z_1^k\dd z\lesssim_k(W/a)^2 .
\end{equation}
In fact $|dI_*/dH|=2|ab|H/q\gtrsim r$ since $aH\asymp qr$ and $b\ne0$. It stays comparable throughout the disk. Each arc at fixed $H$ has length $O(W/a)$, and the interval of distances has length $O(W/a)$. A period in the vertex value has finite logarithmic moments by integration. Incomplete periods cost at most a constant times the same bound since $rW/a\gg1$.

For a nearest level, if nonzero and present, \eqref{eq:vertex} after division by $qH\beta$ gives at most
\[
 \frac Cq\min\left(1,\frac{\sqrt q\,\beta}{\sqrt{|I-I_*|}}\right).
\]
We sum first where the second entry is below one by a geometric series, then count the remaining dyadic heights. The cost before the weight is $O((\log(2W)+Z_1)/W)$ for $W\ge1$. Other levels including any tie cost at most
\begin{equation}\label{eq:sqrt}
 \frac C{\sqrt W}\sum_{\substack{I\ne0,\ |I-I_0|\le CW\\ |I-I_*|\ge1/2}}
 \frac{D_{a,b}(I)}{\sqrt{|I-I_*|}} .
\end{equation}

Suppose $W\ge2$, $a\le W^{20}$. In \eqref{eq:sqrt} the levels within $\sqrt W$ of the vertex cost $O_\eps(W^{-1/4+\eps} Z_0)$ by \eqref{eq:crude}, since the inverse square roots sum to $O(W^{1/4})$. We group larger distances up to a fixed multiple of $W$ dyadically. At distance of order $L$ the interval costs $O(\sqrt{L/W}(1+W^{-.03}Z_0))$ by \eqref{eq:avg}, enlarging short end pieces within the fixed enlargement defining $Z_0$. For distances beyond a large multiple of $W$ apply \eqref{eq:avg} on the full interval with denominator at least $\sqrt W$. Combining these estimates with \eqref{eq:crude} for the nearest term and \eqref{eq:avg} in \eqref{eq:levelsum} gives the bound
\[
 C+CW^{-.02}Z_0Z_1
\]
apart from the errors already controlled. The constant is integrated once, since we chose just one minimizer per pair. The second term has bounded 400th integral in $z$. Indeed use \eqref{eq:z0} and \eqref{eq:z1} with $k=800$ and Cauchy--Schwarz on each disk. By \eqref{eq:area} and summation over dyadic $A\ge1$, at fixed $W$ the integral of the 400th power is $O(W^{-8}W^3W^{1/2})$, summable in $W$. H\"older against $F$ gives $O(m+m^{399/400})$.

If $W<2$ or $a>W^{20}$, use \eqref{eq:crude} in \eqref{eq:levelsum} and \eqref{eq:sqrt}, with the sum of inverse square roots $O(\sqrt W)$ in the vertex case. Including the nearest term gives
\[
 \lesssim (1+1/W)(AW_+)^{.01}Z_0Z_1 .
\]
This has bounded $3/2$ power integral. Indeed, by \eqref{eq:z0} and \eqref{eq:z1} with $k=3$, and the area bound \eqref{eq:area}, it suffices to sum
\[
 (1+1/W)^{3/2}(AW_+)^{.015}\frac{W^2 W_+^{3/2}}A
\]
over the specified dyadic $A,W$. At small $W$ the power is $W^{1/2}$ and the $A$ sum converges. At large $W$ the tail starts at $A\gtrsim W^{20}$, giving convergence also in $W$. H\"older against $F$ gives $O(m^{1/3})$. This proves \eqref{eq:row}. Integrating against $F(y)$ and using symmetry proves \eqref{eq:first} and completes Proposition~\ref{prop:energy}.

\section{The deficit and the area at infinity}\label{sec:tail}

We prove Theorem~\ref{thm:def} by contradiction. Suppose that on every bounded disk $B$,
\begin{equation}\label{eq:little}
 \|\Delta_v g\|_{L^2(B)}^2=o(|v|)\quad(v\to0).
\end{equation}
Since $g$ is bounded, multiplying it by a smooth compactly supported function preserves this estimate. We fix such a function $0\le\varphi\le1$ and put $h=\varphi f$. We choose $\varphi$ equal to one on a sufficiently large disk and $\eta>0$ small enough that
\begin{equation}\label{eq:mass}
 (1-\eta)V^{-1}\int h>b-\lambda/4 .
\end{equation}
Here the size of the deficit determines the permitted loss. At level $k$ we have $b=k$ and $\lambda=1$, so even discarding a fraction $1/k$ of the mean could erase the difference we need. We use Lemma~\ref{lem:retain} with this $\eta$.

\subsection{Two scales of smoothing}

For $U\ge L\ge2$ write $Q_{U,L}=P_U-P_L$. The equation $h=\varphi g-\varphi G$ bounds the change in $h$ between these two scales by the contribution of an intermediate range of distances. Near the origin the half derivative suffices. Very far away both smoothings see approximately the same average.

\begin{lemma}\label{lem:band}
For $2\le S<M$, a fixed sufficiently large disk $B$ containing the support of $\varphi$ and any $\eps>0$,
\begin{equation}\label{eq:band}
 \|Q_{U,L}h\|_2\lesssim_\eps S^{1+\eps}L^{-1/2}
 +\|G_{E\cap\{S\le|y|\le M\}}\|_{L^2(B)}+U^3M^{-1/3}+L^{-1}.
\end{equation}
\end{lemma}
\begin{proof}
Averaging \eqref{eq:little} with the cutoff gives $\|Q_{U,L}(\varphi g)\|_2\lesssim L^{-1/2}$. In $G$ we split the input at distances $S,M$. For $|y|\asymp R$ large only circle radii comparable to $R$ occur on the enlarged disk. Their angular derivatives cost $O_\eps(R^\eps)$ by \eqref{eq:mult}. Lemma~\ref{lem:half} with cutoff, summed over dyadic ranges up to $S$, gives the first term since $\|f\|_2<\infty$. Bounded distances involve only finitely many circles. Positivity and $f\le C\ind_E$ give the middle norm by $L^2$ contraction of the smoothings.

For $|y|>M$ we apply \eqref{eq:disk} to $z\mapsto\varphi(z)T^2\psi(T(x-z))$ with $T=U,L$. After integration against $f(y)$ the error is $O(U^3 M^{-1/3}\|f\|_1)$ on a fixed output disk. The main terms differ by a constant multiple of $Q_{U,L}\varphi$, of size $O(L^{-1})$.
\end{proof}

By evenness, $\int h\dd k_y^*\le\int f\dd k_y=G(y)\le b-\lambda$ for almost every $y\in E$. On the other hand \eqref{eq:retain} and \eqref{eq:mass} show that smoothing $k_y^*$ at $L=N^{.1}$ brings the integral above $b-\lambda/4$, even after further averaging at $T=T_N$. For $Y\subset E\cap\{N\le |y|\le N^{1+\rho}\}$ of area $m$ we therefore have
\begin{equation}\label{eq:gap}
 \pair{h}{(P_LP_T-\hi)G_Y^*}\ge(\lambda/2)m ,
\end{equation}
since $G_Y^*$ as a measure is $\int_Y k_y^*\dd y$. The reason for inserting $P_T$ is that the first estimate in Proposition~\ref{prop:energy} controls precisely this smoothing. To insert it in the second term too, we use
\[
 |\pair{h}{(P_T^2-\hi)G_Y^*}|\lesssim N^{-.008}\sqrt m .
\]
Indeed $P_T^2$ means two successive convolutions, and $P_T^2-\hi=(P_T+\hi)(P_T-\hi)$. The relevant radii lie between $N/2$ and $2N^{1+\rho}$. Summing \eqref{eq:half} with \eqref{eq:mult} costs $O_\eps(N^{(1+\rho)(1+\eps)}T^{-1/2}\sqrt m)$, which gives the stated saving.

After subtraction the pairing in \eqref{eq:gap} becomes $-\pair{Q_{T,L}h}{P_TG_Y^*}$. By \eqref{eq:first},
\[
 m\lesssim \|Q_{T,L}h\|_2(m^{2/3}+N^{-\gamma/2}\sqrt m)+N^{-.008}\sqrt m .
\]
For $m\ge N^{-\eta_1}$ with $0<\eta_1<\min(.016,3\gamma)$ the last term is $o(m)$ and $N^{-\gamma}m\le m^{4/3}$. Thus for all $m\le1$,
\[
 m\lesssim \|Q_{T,L}h\|_2^3+N^{-\eta_1}.
\]
For $Y'\subset E$ we have $G_{Y'}\le G/d_*$ and $\int_B G_{Y'}\lesssim |Y'|$ by the bounded local mass in \eqref{eq:disk} and local finiteness at bounded distances. Hence the middle norm in \eqref{eq:band} is at most a constant times the square root of the corresponding area. With $S=N^{.03}$ and $M=N^{100}$ the other terms save powers. Writing $m(a,b)=|E\cap\{a\le |y|<b\}|$, we obtain for some $\kappa>0$
\begin{equation}\label{eq:firstrec}
 m(N,N^{1+\rho})\lesssim m(N^{.03},N^{100})^{3/2}+N^{-\kappa}.
\end{equation}

\subsection{Starting with finite area}

The finite upper endpoint in \eqref{eq:firstrec} matters because the larger band can be covered by a bounded number of the smaller bands. We make this observation precise for both of our iterations.

\begin{lemma}\label{lem:iteration}
Suppose that for fixed $0<u<1<q<v$, $p>1$ and $\kappa>0$,
\[
 m(N,N^q)\lesssim m(N^u,N^v)^p+N^{-\kappa}
\]
for all large $N$. Then $m(N,\infty)\lesssim_A \cL_N^{-A}$ for every $A>0$. If $pu>q$, then $m(N,\infty)\lesssim N^{-c}$ for some $c>0$.
\end{lemma}
\begin{proof}
Put $R_j=\exp(q^j)$, $B_j=\sup_{i\ge j}m(R_i,R_{i+1})$ and $d=\lceil\log(1/u)/\log q\rceil$. The band from $R_i^u$ to $R_i^v$ lies in a bounded number of consecutive annuli starting at $R_{i-d}$. Taking suprema gives
\[
 B_j\le CB_{j-d}^p+C\exp(-\kappa q^j).
\]
Since $B_j\to0$ by finite area, for $1<p'<p$ the right side is at most $\max(B_{j-d}^{p'},\exp(-\kappa q^j/2))$ for all large $j$. Choose $1<\alpha\le\min(q,(p')^{1/d})$. Induction gives $B_j\le\exp(-c\alpha^j)$ with $c$ small enough for the initial $d$ indices and $c\le\kappa/2$. Summing over later indices preserves this estimate with smaller $c$. For $R_j\le N<R_{j+1}$ the quantity $\alpha^j$ is comparable to $(\log N)^{\log\alpha/\log q}$. If $pu>q$ then $q^d\le q/u<p$, so we may take $\alpha=q$.
\end{proof}

Applying this lemma to \eqref{eq:firstrec} gives decay faster than every inverse power of $\log N$. In particular
\begin{equation}\label{eq:logosc}
 \|(\hi-P_L)h\|_2\lesssim_A \cL_L^{-A}\qquad(A>0).
\end{equation}
Indeed \eqref{eq:little} bounds the contribution of $\varphi g$. For $\varphi G$ use Lemma~\ref{lem:half} up to distance $L^{.4}$ as in \eqref{eq:band} and the square root of the remaining area beyond it.

\subsection{Reaching a power of the radius}

The logarithmic decay now compensates for the multiplicities in \eqref{eq:fine}. Uniformly for $N\le|y|\le2N$ we obtain
\begin{equation}\label{eq:sample}
 \pair{h}{P_{N^{.9}}k_y}=V^{-1}\int h+o(1).
\end{equation}
To compare with $P_{N^{.1}}$ in \eqref{eq:retain}, split $h$ into $h-P_{N^{.05}}h$ and $P_{N^{.05}}h$. For the first part we use \eqref{eq:logosc} with \eqref{eq:fine} on an enlarged disk. The second has gradient $O(N^{.05}\|h\|_\infty)$, so the change under either smoothing is $O(N^{-.05})$ against the locally bounded mass.

Let $Y=E\cap\{N\le|y|<2N\}$ and $m=|Y|$. Integrating \eqref{eq:sample} over $Y$ gives a gap of at least $(\lambda/2)m$ above $\pair{h}{G_Y}$. Replacing the latter by $\pair{h}{P_{N^{20}}G_Y}$ costs $O(N^{-8}\sqrt m)$ by \eqref{eq:half}. For $m\ge N^{-1}$ this is $o(m)$. Moving the difference to $h$, squaring and applying \eqref{eq:second} gives
\[
 m^{.52}\lesssim\cL_N^C\|Q_{N^{20},N^{.9}}h\|_2^2 .
\]
In \eqref{eq:band} use $S=N^{.4}$ and $M=N^{300}$. The squared near term costs $O(N^{-.1+.8\eps})$ and the far error before squaring is $O(N^{-40})$. The middle band is a union of $O(\log N)$ dyadic pieces, to each of which \eqref{eq:second} applies with mass bounded by the entire band mass. The triangle inequality gives
\[
 m^{.52}\lesssim\cL_N^C m(N^{.4},N^{300})^{1.48}+N^{-.07}
\]
also for $m<N^{-1}$. Raising to the power $1/.52$ and summing over dyadic pieces between $N$ and $N^{1+\rho}$ enlarges the upper endpoint to at most $N^{301}$. Since $1.48/.52>2.7$, the excess power of the band mass absorbs every logarithmic factor by Lemma~\ref{lem:iteration} applied to \eqref{eq:firstrec}. Thus
\[
 m(N,N^{1+\rho})\lesssim m(N^{.4},N^{301})^{2.7}+N^{-.1}.
\]
Now $.4\cdot2.7=1.08>1+\rho$. Lemma~\ref{lem:iteration} yields
\begin{equation}\label{eq:power}
 m(N,\infty)\lesssim N^{-c}\qquad\text{for some }c>0.
\end{equation}

\subsection{Passing the threshold for summability}

For a dyadic piece $Y_R=E\cap\{R\le|y|<2R\}$ write $u_R=\varphi(\mu*(f\ind_{Y_R}))$. If \eqref{eq:power} holds with $0<c\le3$, then
\begin{equation}\label{eq:shell}
 \|(\hi-P_T)u_R\|_2^2
 \lesssim_\eps \min\{\cL_R^C R^{-1.48c},\, R^{2+\eps-c}/T\}.
\end{equation}
The first bound is \eqref{eq:second} by positivity and the second follows from Lemma~\ref{lem:half} with cutoff since $\|f\ind_{Y_R}\|_2^2\lesssim R^{-c}$. Bounded distances cost $O(1/T)$ in squared norm. For $c<2$ the two powers balance at $R=T^{1/(2+.48c)}$ ignoring the arbitrarily small $\eps$. Summing norms below this radius with the second bound and above it with the first, then using \eqref{eq:little}, gives
\begin{equation}\label{eq:powerosc}
 \|(\hi-P_T)h\|_2^2\lesssim_d T^{-d},\qquad
 0<d<\min\left(1,\frac{1.48c}{2+.48c}\right).
\end{equation}
The strict inequality absorbs the small power loss also at $c=2$. Above two the second bound alone is summable in norm.

We can now increase the exponent $.9$ in \eqref{eq:sample} to any fixed $a_0\ge.9$ with $a_0(1-d)<1$. Indeed telescope to $N^{a_0}$ by doublings with a possible shorter last step. For $T\le T'\le2T$ the identity
\[
 P_{T'}-P_T=P_{T'}(\hi-P_T)-P_T(\hi-P_{T'})
\]
and \eqref{eq:fine}, \eqref{eq:powerosc} bound the pairing of the difference by $O(\cL_N^C T^{-d/2}(1+T/N)^{1/2})$. Below $N$ the power $T^{-d/2}$ suffices, and above $N$ the largest term apart from logarithms is $O(N^{(a_0(1-d)-1)/2})$.

Integrating this finer sampling formula over $Y$ and comparing directly with $\pair{h}{G_Y}$ gives, for $m\ge N^{-3}$,
\[
 m^2\lesssim\|(\hi-P_{N^{a_0}})h\|_2^2\|G_Y\|_{L^2(B)}^2
 \lesssim \cL_N^C N^{-a_0d}m^{1.48}.
\]
Consequently \eqref{eq:power} holds with every $c'<\min(3,a_0d/.52)$ by dyadic summation. For $c<2$, letting $d$ and then $a_0$ approach their upper bounds gives the limiting ratio
\[
 \frac1{.52c}\frac{1.48c}{2+.48c-1.48c}=\frac{1.48}{.52(2-c)}>1.4.
\]
At $c=2$ the ratio is unbounded. Increasing $c$ by a factor $1.2$ at each step therefore gives $c>2$ after finitely many steps.

\begin{proof}[End of the proof of Theorem~\ref{thm:def}]
For any fixed smooth compact cutoff $\varphi$ the second bound of \eqref{eq:shell} holds also for $\Delta_v$ with $T=1/|v|$. Choosing $\eps<c-2$ gives a summable bound on $\sqrt T\|\Delta_v u_R\|_2$ over the shells. For each fixed shell this quantity tends to zero. Indeed approximate the input in $L^2$ by smooth functions supported on a slightly larger bounded set. Lemma~\ref{lem:half} bounds the normalized error uniformly, and differentiating the smooth output gives an unnormalized difference of order $|v|$. The same argument covers the bounded central part. Thus \eqref{eq:little} holds for $\varphi G$, and hence for $\varphi f$.

We take $\varphi=1$ on a neighborhood of any prescribed disk $B$. A change of membership in $E$ costs at least $d_*$ in the value of $f$, so
\[
 \|\Delta_v\ind_E\|_{L^1(B)}\le d_*^{-2}\|\Delta_v f\|_{L^2(B)}^2=o(|v|).
\]
Subdividing a fixed translation into $j$ equal steps on a larger disk and letting $j\to\infty$ gives zero $L^1$ difference. Every smoothing of $\ind_E$ is then translation invariant and integrable, hence zero, contradicting $|E|>0$.
\end{proof}

\begin{corollary}\label{cor:angles}
For an arithmetic lattice, a measurable $E$ and a positive integer $k$, the set of angles $\theta$ for which $C_E(\cdot,\theta)=k$ almost everywhere is closed and nowhere dense.
\end{corollary}
\begin{proof}
If the set of angles is nonempty then $|E|=kV$. On any fixed disk $B$ the sum over $|v|\le R$ is continuous in $\theta$ with values in $L^1(B)$ by continuity of translation. The rest has integral at most $C_B m(R-C_B,\infty)$ uniformly in angle, since a translated disk contains boundedly many lattice points. Passing to the limit on increasing disks gives closedness. Theorem~\ref{thm:arc} excludes interior.
\end{proof}

\section{Point sets in unions of lattice translates}\label{sec:ext}

For a lattice, constant periodization is equivalent to vanishing at every nonzero dual frequency \cite[p.~2072, (2)--(3)]{MY}. Deleting points can destroy periodicity, but a mean Fourier coefficient at a dual lattice vector still records the density of the points left in each translate. We use this observation to recover a full lattice of zeros of the Fourier transform of $\ind_E$.

A positive measure $\nu$ on the plane is \emph{translation bounded} if its masses on unit squares are uniformly bounded. Let $\Gamma^*=\{\xi:\xi\cdot v\in\Z\text{ for all }v\in\Gamma\}$.

\begin{theorem}\label{thm:extract}
Suppose $\Gamma$ is arithmetic, $\nu$ is translation bounded and on one sequence of centered squares $Q_j$ of side tending to infinity the limits
\[
 c(\xi)=\lim_{j\to\infty}\frac1{|Q_j|}\int_{Q_j}e^{-2\pi i y\cdot\xi}\dd\nu(y)
\]
exist for all $\xi\in\Gamma^*$. Suppose there are finitely many $z_a\in\R^2$ and $d_a\in\mathbb C$ with $\sum_a d_a\ne0$ such that outside finitely many lines,
\begin{equation}\label{eq:exp}
 c(\xi)=\sum_a d_a e^{-2\pi i z_a\cdot\xi}\qquad(\xi\in\Gamma^*).
\end{equation}
For a measurable set $E$ of finite positive area, the function
\[
 x\longmapsto \int\ind_E(x-R_\theta y)\dd\nu(y)
\]
cannot be constant almost everywhere for almost every angle in a nonempty open arc, even if the constant depends on the angle.
\end{theorem}

Two different operations on the dual lattice enter the proof. Dilation prevents cancellation in the exponential sum. Small rotations then move each frequency away from the exceptional lines.

\begin{lemma}\label{lem:special}
There exists an integer $M\ge1$ such that the right side of \eqref{eq:exp} is nonzero at every point of $M\Gamma^*$.
\end{lemma}
\begin{proof}
Every nonzero finitely generated $\Z$-algebra has a finite
residue field. Indeed its quotient by any maximal ideal is a field
finitely generated as a ring, hence finite by Nica
\cite[Lemma~3.2(iii)]{Nica}.

We apply this to the ring generated by the $d_a$, the inverse of their sum, and all phases $e^{-2\pi i z_a\cdot\xi}$ on a basis of $\Gamma^*$ together with their inverses. Their phase images have finite multiplicative orders. For a common multiple $M$ of the orders, every phase at $\xi\in M\Gamma^*$ maps to one. The sum then maps to the nonzero image of $\sum_a d_a$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:extract}]
Write $f=\ind_E$. Averaging the asserted count over $R_\theta Q_j$ against the Fourier phase at $R_\theta\xi$ gives in the limit
\begin{equation}\label{eq:fourier}
 \widehat f(R_\theta\xi)c(\xi).
\end{equation}
Indeed after substituting $u=x-R_\theta y$ the inner integral in $y$ uses $Q_j-R_{-\theta}u$. For fixed $u$ the symmetric difference with $Q_j$ lies in a boundary strip of fixed width, of relative mass tending to zero by translation boundedness. The normalized integrals are uniformly bounded for all $u$ and large $j$, so dominated convergence applies against $f$. At any good angle \eqref{eq:fourier} vanishes for every nonzero $\xi\in\Gamma^*$, since the mean of a nonconstant character on expanding squares tends to zero.

The Gram matrix of the dual basis is the inverse of the original Gram matrix, hence proportional to a positive rational matrix $B$. In this basis put
\[
 J=B^{-1}\begin{pmatrix}0&-1\\1&0\end{pmatrix},\qquad
 U_t=(\hi-tJ)^{-1}(\hi+tJ).
\]
Since $BJ+J^\top B=0$, the matrices $U_t$ preserve $B$, and continuity gives determinant one near zero. Small distinct rational $t$ give distinct rotations with rational matrices, since $(U_t-\hi)(U_t+\hi)^{-1}=tJ$.

We choose an open subarc with closure inside the given arc. For $n_{\rm exc}$ exceptional lines take $2n_{\rm exc}+1$ such rotations so small that subtracting their angles from any angle in the subarc stays in the given arc. Let $D_0$ clear their matrix denominators. For any nonzero $\xi\in MD_0\Gamma^*$ the rotated vectors belong to $M\Gamma^*$, and at least one avoids all the lines since each line meets its circle at most twice. Its coefficient is nonzero by Lemma~\ref{lem:special}. Applying \eqref{eq:fourier} at the compensating angle gives
\[
 \widehat f(R_\theta\xi)=0\qquad(0\ne\xi\in MD_0\Gamma^*)
\]
simultaneously for almost every $\theta$ in the subarc, since only a finite union of translates of the exceptional angle set is removed.

For each such $\theta$ the periodization of $f$ over $R_\theta(\Gamma/(MD_0))$ is integrable on a cell. Integrating over that cell gives its nonconstant Fourier coefficients as the displayed samples divided by the cell area. Fourier uniqueness on the torus makes the periodization constant almost everywhere. This constant is positive, finite and an integer because the periodization counts points. Theorem~\ref{thm:arc} gives the contradiction.
\end{proof}

For finite patterns of at least two points and for $\Z\times\{0\}$, Kolountzakis and Papadimitrakis \cite[Theorems~1--2]{Patterns} excluded measurable sets giving count one for every orthogonal transformation and almost every translation. Those patterns have zero planar density. The next corollary assumes finite area, which forces positive density along the chosen squares and allows us to treat arbitrary deletions.

\begin{corollary}\label{cor:subsets}
Let $E$ be measurable with $0<|E|<\infty$ and let $\Lambda$ be any subset of a finite union of translates of an arithmetic lattice. For any nonempty open arc $I$ and positive integer $k$, the equality $\#(E\cap(x+R_\theta\Lambda))=k$ cannot hold for almost every $\theta\in I$ and almost every $x\in\R^2$.
\end{corollary}
\begin{proof}
We assign each point to one translate and pass to a common subsequence of expanding squares on which the counts in each part divided by area converge. These limits are nonnegative and give \eqref{eq:exp} for the counting measure, since each phase is constant on each translate at dual frequencies. Their sum is $k/|E|$ by \eqref{eq:fourier} at zero for any good angle. The sign of the rotated vectors in the count can be reversed by shifting the arc by $\pi$. Theorem~\ref{thm:extract} applies.
\end{proof}

\begin{corollary}\label{cor:mixture}
The conclusion of Theorem~\ref{thm:extract} holds for a finite sum of positively weighted counting measures of translated full-rank plane lattices if at least one lattice is arithmetic. Common points carry the sum of their weights.
\end{corollary}
\begin{proof}
Two lattices are commensurable if they share a sublattice of finite index in each. For the class of the arithmetic lattice choose a common such sublattice $\Gamma$ by intersection. It is arithmetic. This class consists of finite unions of translates of $\Gamma$ and contributes a sum as in \eqref{eq:exp} with positive coefficients, by counting cells. For any other lattice the mean coefficient vanishes off its dual, since translating by a lattice vector preserves the average up to a vanishing boundary error and multiplies it by the corresponding phase. On its dual the coefficient equals the phase of the translating vector times the density, again by counting cells. Its dual intersects $\Gamma^*$ in rank at most one, since a full-rank intersection implies rational changes of basis for the dual lattices and hence for the original ones. Thus these other terms contribute only on finitely many lines.
\end{proof}

\subsection*{Two questions about rotations}

Corollary~\ref{cor:angles} leaves a measure question. For the square lattice, can the closed set of angles giving level one almost everywhere have positive length? The proof of Theorem~\ref{thm:mean} uses a smooth nonnegative density, whose positivity set always contains an interval. A closed set of positive length need not contain any interval.

A second question concerns the shape of the lattice. Does Theorem~\ref{thm:arc} hold for every full-rank plane lattice, for example the rectangular lattice generated by $(1,0)$ and $(0,2^{1/4})$? Its squared side lengths have irrational ratio, so no common dilation puts them on the integer scale used in \eqref{eq:par}.

\end{document}